\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting Word Orbits of One Permutation. Deterministic approximation, exact weights and bit-flip quotients},pdfauthor={Nuutti Kuosa}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\sharpP}{\#\mathsf P}
\newcommand{\FP}{\mathsf{FP}}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\title{Counting Word Orbits of One Permutation\\[3pt]\large Deterministic approximation, exact weights and bit-flip quotients}
\author{Nuutti Kuosa}
\date{Revision 6, 13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A permutation of $n$ positions rotates several rings of bits in unison. How many different binary words remain if we identify words related by a rotation? Exact counting is $\sharpP$-complete under polynomial-time Turing reductions even for distinct ring lengths that are products of two different odd primes. The graph joining the two primes of each ring may be connected, planar, bipartite and subcubic.

For \emph{every} explicit permutation and integer $b\ge1$ we approximate the orbit count deterministically from below with relative error at most $2^{-b}$ in
$\exp\bigl(O((b/\log^2(2+b))^{1/3})\bigr)\poly(n,b)$
bit operations. We count exactly the powers with at least $n-L$ cycles, grouped by their numbers of cycles and fixed points. The exponential factor then depends on $L$ in place of $b$.

On the prime-pair instances, counting fixed-point-free powers is also $\sharpP$-complete under the same reductions. Prescribing the number of cycles or moved positions gives NP-complete decision problems. Complementing one output bit leads to a division problem in which a quotient is easy to construct but computing polynomially many low bits of the number of quotient classes is $\sharpP$-hard under these reductions. Bounded treewidth of the prime graph gives polynomial algorithms for all these problems.
\end{abstract}

\section{One rotation and two counts}

Take three rings of $15$, $35$ and $21$ positions. Put one bit at each position to form a word. Advance every ring by one place. Two words are equivalent if one is obtained from the other by turning every ring by the \emph{same} number of places. With pairwise coprime lengths the turns could be chosen independently, by the Chinese remainder theorem. Here the turns on the first two rings have to agree modulo five. The other pairs share restrictions modulo seven and three. The primes and the rings form a triangle.

In general let $\pi$ permute $n$ positions (wires). A \emph{ring} is one cycle of $\pi$, and a \emph{turn} $a$ applies $\pi^a$. Except in Section~\ref{approx}, we assume $m\ge1$ rings of distinct lengths $p_up_v$, where $p_u,p_v$ are distinct odd primes. The \emph{prime graph} $H$ has one vertex per prime used and one edge $uv$ per ring. It records arithmetic overlap. The wiring graph itself is a disjoint union of directed cycles.

Write $W$ for the induced permutation of the $2^n$ binary words. Its cycles are the \emph{word orbits}. Their number $C$ is the cycle index of $\langle\pi\rangle$ evaluated at $(2,\ldots,2)$. We will also ask how many cycles $\pi^a$ has \emph{on positions}. A turn with $j$ such cycles fixes exactly $2^j$ words. This identity links the two questions.

Fix an output position $i_0$ and complement that bit on every input. Thus $B(x)=W(x)\oplus e_{i_0}$, where $e_{i_0}$ is the unit vector at $i_0$ and $\oplus$ denotes bitwise addition modulo two. A finite system is a function on a nonempty finite set. Products act coordinatewise, and isomorphisms are arbitrary bijections intertwining the functions. Let $C_t$ denote one cycle of length $t$. Write
\[
 N=\#\{X\text{ up to isomorphism}\mid C_2\times X\cong B\}.
\]
The input lists the wires explicitly. A truth table would have $2^n$ rows. We do not require a circuit description of $X$. We ask for $N\bmod 2^q$, with $q\ge1$ given in unary. The full integer can require substantially more space. Our bounds count bit operations.

Why count quotients when one is easy to construct? The two fixed points $C_1\sqcup C_1$ and the single cycle $C_2$ are different systems, yet multiplying either by $C_2$ gives two $2$-cycles. In our setting the output flip exposes a $C_2$ factor, and counting the possible second factors reveals information about the original word orbits. For $m\ge3$, Lemma~\ref{bridge} gives \mbox{$4(N-1)\equiv C\pmod{2^{2m-2}}$}.

\begin{theorem}\label{main}
On every class of prime graphs of bounded treewidth, both $C$ and the low $q$ bits of $N$ are computable in deterministic polynomial time. On connected planar bipartite prime graphs of maximum degree three, $C$ is $\sharpP$-complete and the low-bit problem is $\sharpP$-hard under polynomial-time Turing reductions. The latter is computable with one $\sharpP$ query. In both lower bounds the girth and distance between any two degree-three vertices can exceed any fixed constant. The hard quotient instances have $q=2m-4$, odd $N$, and a supplied quotient circuit.
\end{theorem}

If each prime occurs in at most two ring lengths, the prime graph has treewidth at most two. Three occurrences already suffice for hardness. Conversely, a star permits arbitrarily many uses of one prime at treewidth one.

\begin{corollary}\label{struct}
Fix a class of finite simple graphs closed under taking topological minors, or a class defined by finitely many forbidden ordinary subgraphs. Allow all injective assignments of odd prime labels, and restrict to graphs with at least one edge and no isolated vertices. The two problems are polynomial-time solvable at bounded treewidth. At unbounded treewidth they have the hardness conclusions of Theorem~\ref{main}.
\end{corollary}

Every such graph can be used as a prime graph. Assign distinct odd primes to its vertices. Unique factorization makes the edge products distinct, and the absence of isolated vertices ensures that every assigned prime occurs.

\paragraph{One polynomial connects counting and decision.}
Let $M$ be the order of $\pi$. Write $D(a)$ for the number of cycles of $\pi^a$, including fixed points, and $\operatorname{fix}(\pi^a)$ for the number of fixed points. Consider
\[
  G_\pi(z,u)=\sum_{a=0}^{M-1} z^{D(a)}u^{\operatorname{fix}(\pi^a)}.
\]
On the rings of lengths $15,35,21$, a turn by $15$ gives $15+5+3=23$ cycles. Only the first ring is fixed pointwise. This turn contributes $z^{23}u^{15}$ and fixes $2^{23}$ binary words.

Averaging fixed words gives $C=G_\pi(2,1)/M$. Corollary~\ref{coeff} counts turns with exactly $j$ cycles by computing the coefficient of $z^j$ in $G_\pi(z,1)$. Theorem~\ref{positivity} asks whether this coefficient is positive. Theorem~\ref{hamming} asks the same question about $u^j$ in $G_\pi(1,u)$, now prescribing $n-j$ moved positions. Its constant term $G_\pi(1,0)$ counts the powers with no fixed point on positions.

\paragraph{What can be recovered efficiently?}
The turn by $15$ has $48$ fewer cycles than the identity on the $71$ positions. Its contribution to the orbit average is consequently only $2^{-48}$ times the identity's. There could be many such turns. In Section~\ref{approx} we bound their \emph{total} contribution and compute the remaining coefficients exactly. Theorem~\ref{precision} gives a deterministic relative approximation to $C$ for arbitrary ring lengths. Relative accuracy gives no guarantee on the low bits of $N$.

\paragraph{Results at a glance.}
The table separates hardness results for rings of length $p_up_v$ from algorithms for arbitrary explicit permutations. The counting lower bounds use polynomial-time Turing reductions.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Question & Result & Reference\\
\midrule
\multicolumn{3}{@{}l}{\emph{Connected planar prime graphs of maximum degree three}}\\[2pt]
Word orbits $C$ & $\sharpP$-complete & Thm.~\ref{main}\\
Low $q$ bits of $N$ & $\sharpP$-hard, one $\sharpP$ query suffices & Thm.~\ref{main}\\
Fixed-point-free powers & $\sharpP$-complete & Cor.~\ref{coeff}\\
Exact Cayley or Hamming weight & $\mathsf{NP}$-complete & Thms.~\ref{positivity}, \ref{hamming}\\
Exact movement & $\mathsf{NP}$-complete & Cor.~\ref{mov}\\
\midrule
\multicolumn{3}{@{}l}{\emph{For every explicit permutation}, with $F(x)=(x/\log^2(2+x))^{1/3}$}\\[2pt]
$[z^{n-h}u^k]G_\pi$ for $0\le h\le L$ & $\exp(O(F(L)))\poly(n)$, exact & Thm.~\ref{precision}\\
$C$ to relative error $2^{-b}$ & $\exp(O(F(b)))\poly(n,b)$ & Thm.~\ref{precision}\\
\bottomrule
\end{tabular*}
\end{center}
The first three hardness results hold even for bipartite prime graphs. Whether the decision problems in the next two rows remain $\mathsf{NP}$-complete under this restriction is open. All five rows admit polynomial-time algorithms at bounded treewidth of the prime graph.

\paragraph{Earlier counting results.}
For groups given by a list of generators, Goldberg~\cite{goldberg} proved hardness of cycle-index evaluation for fixed nonnegative integer values whenever some $y_i$ is nonzero and differs from $y_1^i$. In particular $y_i=2$ works already at $i=2$. Jerrum~\cite[Theorem 1]{jerrum} assigns an action to each edge and recovers independent-set counts by interpolation. On graphs without isolated vertices his vertex involutions generate $(C_2)^{|V|}$. These results allow many generators. Gurjar~\cite{gurjar} discusses special cases for cyclic groups.

\paragraph{One generator.}
The Chinese remainder theorem already encodes simultaneous choices in powers of one permutation. See Rosowski~\cite{rosowski} and, specifically for a prime $p_v$ per vertex and a ring of length $p_up_v$ per edge, Scheder and Tantow~\cite[Lemmas 3 and 4]{scheder}. In a cyclic group there is at most one involution. Replacing the independent involutions in Jerrum's construction by rotations of distinct prime orders changes both the number of turns realizing a choice and the number of words fixed by each turn. The key step in our counting reduction is to recover the independent-set polynomial despite these unequal weights.

\paragraph{A coarser question can be harder.}
Lohrey and Rosowski~\cite{lohrey} give a logspace test for whether a power has a prescribed cycle type. Indeed, the least common multiple of the parts specifies an order $h$. If $h$ divides the group order $M$, compare the type with that of $\pi^{M/h}$. All elements of order $h$ generate the same subgroup and have the same type. The corresponding normalized cycle-index coefficient is $\varphi(h)/M$ for a match and zero otherwise, including when $h\nmid M$. By contrast, prescribing only the \emph{number} of cycles is NP-complete (Theorem~\ref{positivity}). This is the exact Cayley weight problem. On our odd rings it also determines movement (Corollary~\ref{mov}).

\section{Quotients by a bit flip}\label{quot}

The input here describes a permutation of an entire Boolean cube by its wires and one negation. The lower bound does not apply to division by a fixed cycle when every state or every cycle multiplicity is listed explicitly.

The order of $\pi$ is $M=\prod_{v\in V(H)}p_v$. Let $c_d$ count the orbits of $W$ of length $d\mid M$. Turning a ring of length $s$ by $a$ steps splits it into $\gcd(a,s)$ cycles, so
\[
        D(a)=\sum_{uv\in E(H)}\gcd(a,p_up_v).
\]
The fixed words of $W^a$ are exactly the assignments constant on each cycle of $\pi^a$. Hence
\begin{equation}\label{inv}
  2^{D(a)}=\sum_{d\mid a,\ d\mid M}d c_d,\qquad
  c_d=\frac1d\sum_{a\mid d}\mu(d/a)2^{D(a)}.
\end{equation}
All $c_d$ are multiples of $2^m$, since $D(a)\ge m$ and $d$ is odd.

\begin{lemma}\label{bridge}
A quotient circuit is obtained by restricting $B^2$ to the even-parity half of the cube. For $m\ge3$,
\begin{equation}\label{first}
  N=\prod_{d\mid M}(1+c_d/4),\qquad
  N\equiv 1+C/4\pmod{2^{2m-4}}.
\end{equation}
\end{lemma}
\begin{proof}
Let $E$ be the even-parity words and put $X_0=W|_E$. Let $u$ be the indicator vector of the ring containing $i_0$. Then $W(u)=u$ and $u$ has odd parity. Thus every word can be written uniquely as $y\oplus tu$, with $y\in E$ and $t\in\{0,1\}$ the parity of the word. In these coordinates $W$ sends $(t,y)$ to $(t,X_0(y))$. It consists of two copies of $X_0$.

We now change coordinates so that $B$ switches the two copies. Number the affected ring $i_0,i_1,\ldots,i_{r-1}$ in the direction in which bits travel. Set $v_{i_k}=k\bmod 2$ and set $v$ to zero off the ring. Since $r$ is odd, the alternating pattern changes at every step except the return to $i_0$. Hence $v\oplus W(v)=u\oplus e_{i_0}$. Translating the preceding bijection by $v$ gives
\[
  \Phi(t,y)=v\oplus y\oplus tu,\qquad
  B(\Phi(t,y))=\Phi(1-t,X_0(y)).
\]
Indeed, $B(\Phi(t,y))=W(v)\oplus X_0(y)\oplus tu\oplus e_{i_0}=v\oplus X_0(y)\oplus(1-t)u$. Thus $B\cong C_2\times X_0$. The parity of $\Phi(t,y)$ is the parity of $v$ plus $t$ modulo two, so $E$ corresponds to one fixed value of $t$. Consequently $B^2|_E\cong X_0^2\cong X_0$. The last isomorphism holds because every cycle of $X_0$ has odd length dividing $M$, so squaring keeps it a single cycle. To implement $B^2|_E$ on $n-1$ bits, append their parity, apply $B$ twice and drop the last bit.

Each $d$-cycle of $X_0$ gives two $d$-cycles of $W$ and one $2d$-cycle of $B$. Thus the number $b_{2d}$ of the latter is $c_d/2$.

Every quotient is a permutation, since a noninjective factor would make the product noninjective. Let $x_t$ count its cycles of length $t$. The product of cycles of lengths $2,t$ has $\gcd(2,t)$ cycles of length $\lcm(2,t)$. Only the coordinates $d,2d$ can contribute to $2d$ for odd $d$. Thus $x_d+2x_{2d}=b_{2d}$ independently for each $d\mid M$, and no other positive multiplicity is possible. There are $1+\lfloor c_d/4\rfloor$ choices. For $m\ge3$ the floor is redundant. Each $c_d/4$ is divisible by $2^{m-2}$, so terms of degree at least two in the product vanish at the stated precision.
\end{proof}

\paragraph{Membership.}
To count $C$ in $\sharpP$ we need one recognizable word per orbit. We may choose the position order ourselves. Start each ring at its least position, follow $\pi$, and concatenate the rings in order of their starting positions. This order depends only on $\pi$. Choose a word nondeterministically and accept if it is least in its orbit in this order.

Start with all turns admissible. After each ring, the admissible turns form one residue class modulo the least common multiple of the word periods on the processed rings. On the next ring, try all offsets compatible with this class and keep the least resulting rotation. All offsets producing it form one class modulo the least period of that ring's word. Intersect the two classes by the generalized Chinese remainder theorem. This proves the invariant, and the final modulus is the period of the full word. At most $n$ offsets are tried in total and all moduli have polynomially many bits.

Choosing a suitable order is essential to this argument. Babai and Luks~\cite[Proposition 3.7]{babai} already give a suitable reordering for solvable groups. With an arbitrary prescribed position order, computing the least word can be NP-hard even for one generator~\cite[Theorem 2]{scheder}.

For $m\le2$, $M\le n^2$ and direct inversion and multiplication with floors suffice. Otherwise put $h=m-2$ and $Y_d=c_d/2^m$. Complementing any subset of entire rings acts freely on word orbits. If a nonidentity such operation agreed with a turn on a word, raising the commuting actions to the odd order of the turn would give a nonidentity complementation fixing a word. We can select one word per combined orbit by the same block algorithm, comparing both sign choices on the next block. Opposite sign choices cannot tie as a turn has odd order. Thus $Y_d$ counts polynomially recognizable representatives of period $d$.

Expand $\prod_d(1+2^hY_d)$ through degree $J=\lfloor(q-1)/h\rfloor$. Higher terms are zero modulo $2^q$. One $\sharpP$ machine chooses at most $J$ increasing divisors, one representative for each of those periods, and $h$ free bits per selected divisor. Fixed field widths and zero unused fields give one encoding per choice. This single count gives the requested residue by truncation.

\section{Quotient counts at arbitrary precision}\label{moments}

The orbit count $C$ suffices for the low bits in~\eqref{first}. To go further, we need products of counts for \emph{different} periods. We first convert these to power sums and then evaluate each power sum without distinguishing permutations of its copies.

\begin{lemma}\label{up}
Given an elimination order of fill width $w$ for $H$ and $m\ge3$, the low-bit problem takes at most
\[
             \binom{J+2^{w+1}-1}{J}\poly(n+q)
\]
bit operations and no more space. The polynomial has absolute degree.
\end{lemma}
\begin{proof}
Put $S_j=\sum_{d\mid M}Y_d^j$. We first explain how to use $S_1,\ldots,S_J$ modulo $2^q$. Write $F_j=j!e_j(Y)$ for the elementary symmetric sums with factorials included. Newton's identity gives $F_0=1$ and
\[
 F_j=\sum_{i=1}^{j}(-1)^{i-1}\frac{(j-1)!}{(j-i)!}\,S_i F_{j-i}.
\]
Indeed for $E(z)=\prod_{d\mid M}(1+zY_d)$ one has $E'(z)=E(z)\sum_{i\ge1}(-1)^{i-1}S_i z^{i-1}$ by the product rule and formal geometric series. With $\nu_j=v_2(j!)$ the answer is
\[
       N\equiv\sum_{j=0}^J 2^{hj-\nu_j}
                   F_j\big(j!/2^{\nu_j}\big)^{-1}\pmod{2^q}.
\]
Indeed, over the integers,
\[
 2^{hj-\nu_j}F_j=2^{hj}(j!/2^{\nu_j})e_j(Y).
\]
Since $\nu_j\le j\le hj$, multiplying $F_j$ by $2^{hj-\nu_j}$ preserves congruences modulo $2^q$. We can therefore compute $F_j$ at precision $q$ throughout and invert only the odd factor $j!/2^{\nu_j}$.

To compute $S_j$, expand the $j$th power of~\eqref{inv} after dividing by $2^m$. For a fixed $d$ the summands choose $a_1,\ldots,a_j\mid d$. At vertex $v$ record the set $X_v\subseteq[j]$ of copies with $p_v\mid a_i$. Sum out the choice of whether $p_v\mid d$. If it does not, $X_v$ must be empty. If it does, the denominator contributes $p_v^{-j}$ and the sign changes once per copy omitting that prime. Thus $S_j$ is a sum over all $(X_v)_v$ of a product of vertex and edge factors,
\begin{align*}
 U_v(X_v)&=\mathbf1_{X_v=\varnothing}
               +(-1)^{j-|X_v|}p_v^{-j},\\
 V_{uv}(X_u,X_v)&=2^{w_u|X_u|+w_v|X_v|+w_uw_v|X_u\cap X_v|},
               \qquad w_v=p_v-1.
\end{align*}
Indeed in one copy the edge exponent is $\gcd(a_i,p_up_v)-1$, the subtraction accounting for division by $2^m$ over all edges. The formula is evaluated modulo $2^q$.

Eliminate vertices in the supplied order, making the remaining neighbours of each eliminated vertex a clique. A bag consists of this vertex and those neighbours. The \emph{fill width} $w$ is the largest bag size minus one. Multiply the factors containing the vertex and sum over its possible sets $X_v$, producing a table on the remaining neighbours. Original and intermediate factors are invariant under simultaneous permutation of the $j$ copies. In a bag of size $b$, use the histogram of the $j$ joint membership patterns in $\{0,1\}^b$. Individual set sizes alone would lose the intersection data.

An entry stores the value for \emph{one fixed ordering} of its boundary patterns. Restrict a full bag histogram $H_0$ to any factor scope by projecting each pattern and adding the counts of identical projections. Multiply the corresponding entries. If $H_1$ is the histogram after forgetting $v$, multiply this product by
\[
                 \frac{\prod_{\alpha} H_1(\alpha)!}
                      {\prod_{\gamma} H_0(\gamma)!}
\]
and add to the entry for $H_1$. For each ordering on the smaller scope, positions of each pattern $\alpha$ split between its two extensions in exactly the corresponding binomial number of ways. This proves the entry invariant by induction. Empty-scope factors from separate components multiply.

For example, let $j=4$ and let a bag $(u,v)$ have counts $(2,1,0,1)$ for $00,01,10,11$. Forgetting $v$ gives counts $(3,1)$ on $u$. Fix the order $0001$ on $u$. The last position must extend to $11$. Exactly one of the first three extends to $01$, giving three choices. This is $3!1!/(2!1!0!1!)$. We do not multiply by four for the possible positions of the final $1$ in a reordered boundary. Each table entry refers to one fixed ordering.

There are $T=\binom{j+2^b-1}{j}$ histograms on a bag of size $b$. Generate them as nondecreasing lists of $j$ patterns of $b$ bits, with polynomial work per list. Each list serves as a key of $jb$ bits, so $\log_2 T\le jb$. No array of size $2^b$ is needed.

For each factor, project the patterns in each list to its scope and sort them again, since deleting bits can change their order. Sort the bag rows by these projected keys, merge with the sorted factor table and restore the order by the original keys. To forget a vertex, group rows by their projected keys in the same way and sum their weighted entries. Each sort or merge costs $T\poly(n+q)$ bit operations, since $j\le q$ and $b\le n$.

Compute multinomial coefficients over the integers before reducing, using $O(j\log(j+1))$ bits. Exponents are at most $jn$, table arithmetic is modular, and position lengths can be factored by trial division in time polynomial in $n$. Summing over $j\le J$ and the bags gives the bound.
\end{proof}

This is polynomial at each fixed width, XP in the width and FPT jointly in $w,J$. It does not show FPT in width alone. A suitable order can be obtained from a width-$O(w+1)$ decomposition found by Korhonen's algorithm~\cite{korhonen}, increasing the width bound until successful. Eliminate vertices private to a leaf bag and delete redundant leaves. Histogram elimination has precedents in lifted inference~\cite{milch}. Here it applies to the common divisors in the moment expansion.

\section{Encoding a weighted independent-set polynomial}\label{weights}

Our aim is to read a weighted sum over independent sets from the low bits of an orbit count. We first group the turns according to which prime labels divide them.

Put $S=\{v:p_v\mid a\}$ and recall that $w_v=p_v-1$. The Chinese remainder theorem gives $\prod_{v\notin S}w_v$ turns modulo $M$ for each $S$. By orbit averaging and $\gcd(a,p_up_v)=\prod_{v'\in S\cap\{u,v\}}p_{v'}$,
\begin{equation}\label{avg}
 \frac{MC}{2^m}=\sum_{S\subseteq V(H)} 2^{E(S)}\prod_{v\notin S}w_v,\qquad
 E(S)=\sum_{v\in S}\deg_H(v)w_v+\sum_{uv\in E(H[S])}w_uw_v .
\end{equation}
The left side is an integer by~\eqref{inv}. The right side has only unary and binary factors on $H$. Hence at bounded treewidth $C$ follows by ordinary binary variable elimination in $2^{O(w+1)}\poly(n)$ time. Intermediate integers have polynomial length, since even the unrestricted sum is at most $M2^n$ and the factors are positive integers. This proves the remaining algorithmic part of Theorem~\ref{main}.

\subsection*{The initial part of the sum}

Let $F$ be a connected simple graph on $a$ vertices, of degrees two and three, with a distinguished degree-two vertex. Give the vertices a constant number of types, each of uniform degree, with a separate type for the distinguished vertex. We want to recover
\[
            Z_F(\boldsymbol z)=\sum_{I\text{ independent in }F}
                                      \prod_{v\in I}z_{\mathrm{type}(v)}.
\]

\begin{lemma}\label{interp}
For fixed $L\ge1$, one can recover $Z_F$ with polynomially many nonadaptive queries to either count. For $C$, the prime graph is just $F$. For the low bits of $N$, join the distinguished vertex by a path of length $L$ to a corner of a two-row ladder in which every edge has been replaced by a path of length $L$. Use $q=2m-4$. In each reduction only the prime labels need vary.
\end{lemma}
\begin{proof}
In~\eqref{avg}, an edge with both ends selected adds a product $w_uw_v$ to the exponent. An independent set contributes only a sum of vertex terms. We choose the primes so that the low $b$ bits isolate the weighted sum over independent sets of $F$. For quotient queries the ladder provides the extra precision needed to remove the outside factors. We then normalize the weights and interpolate modulo several small primes.

The core is $F$ in both reductions. Write $d_v$ for the degree of $v\in F$ in the query graph. Only the distinguished vertex changes degree, from two in the orbit queries to three in the quotient queries. We use the following parameters.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Parameter & Purpose\\
\midrule
$A\ge a$, $P=A^6$ & Choose distinct core primes in $[P,2P]$.\\
$b=10aP$ & Retain $b$ low bits after removing outside factors.\\
$t=b+4$ & Use $t$ ladder columns for quotient queries only.\\
$r\in[A^2,2A^2]$ & Interpolate separately modulo each prime $r$.\\
\bottomrule
\end{tabular}
\end{center}
Choose $A$ sufficiently large. Then
\begin{equation}\label{bounds}
 \sum_{v\in F}d_v w_v+\log_2\Big(\prod_{v\in F}p_v\Big)<b<(P-1)^2 .
\end{equation}
\medskip\noindent\textit{Orbit queries.}
Set $H=F$. Compute $MC/2^m$ exactly and keep its low $b$ bits. If $S$ contains the endpoints of an edge, its exponent in~\eqref{avg} is at least $(P-1)^2$. All such terms vanish, leaving just the independent sets. No extra vertices are needed.

\medskip\noindent\textit{Quotient queries.}
Equation~\eqref{first} recovers only $2m-2$ bits of $C$. Dividing $MC$ by $2^m$ leaves $m-2$ bits. We will spend one further bit per vertex outside $F$ to remove a common factor. Thus we need at least $b+2$ more edges than outside vertices. With the core alone, $m-2=|E(F)|-2\le 3a/2-2<b$, so the precision guaranteed by~\eqref{first} falls short of the $b$ bits used in this decoding.

With $t=b+4$ columns the ladder has $2t$ vertices and $3t-2$ edges before subdivision. Let $U$ be all vertices outside $F$ including the internal bridge vertices. Each subdivision adds one edge and one outside vertex. The bridge contributes one extra edge, so
\[
                 m-|U|=|E(F)|+t-1\ge b+3.
\]
Use distinct primes congruent to $3$ modulo $4$ in $[P^2,2P^2]$ for $U$. The prime number theorem in the fixed progression gives $\Omega(P^2/\log P)$ choices, enough for $O_L(aP)$ outside vertices. No result on primes in growing progressions is needed.

Consequently $4(N-1)\equiv C\pmod{2^{2m-2}}$ gives~\eqref{avg} to at least $b+|U|$ bits after the scaling above. If $S$ contains $j>0$ outside vertices, its term has valuation at least
\[
               j(P^2-1)+|U|-j=|U|+j(P^2-2).
\]
If $S$ contains no outside vertex but includes an edge of $F$, its valuation is at least $|U|+(P-1)^2$. All these terms disappear by~\eqref{bounds}. Every surviving term has the common outside factor $\prod_{v\in U}w_v$, of valuation exactly $|U|$. Divide by that power of two and invert the odd part modulo $2^b$.

\medskip\noindent\textit{Common output.}
For either oracle the resulting residue is the low $b$ bits of
\begin{equation}\label{Ysum}
              Y=\sum_{I\text{ independent in }F}
                      2^{\sum_{v\in I}d_vw_v}
                         \prod_{v\in F\setminus I} w_v .
\end{equation}
This recovers $Y$ exactly. The explicit exponential factor in each summand is at most $2^{\sum_{v\in F}d_v w_v}$. The sum of the remaining factors is at most $\prod_{v\in F}(1+w_v)=\prod_{v\in F}p_v$. The first inequality of~\eqref{bounds} gives $Y<2^b$.

\medskip\noindent\textit{Interpolating with ordinary primes.}
For each prime modulus $r\in[A^2,2A^2]$, avoid core labels $p\equiv1\bmod r$. Dividing~\eqref{Ysum} by $\prod_{v\in F}w_v$ in the field gives an independent-set sum with activities
\[
             \lambda_d(p)=2^{d(p-1)}(p-1)^{-1}\pmod r.
\]
We need many activities at each degree, each available on several distinct labels. Fix $d$ and a nonzero activity. For each of the $r-1$ possibilities for $p\bmod(r-1)$, Fermat's theorem fixes the numerator and the activity then fixes $p\bmod r$. Thus there are at most $r-1$ residue classes modulo $r(r-1)$, accounting for $O(P/r+r)$ \emph{integers} in $[P,2P]$. There are $\Omega(P/\log P)$ eligible primes, since the forbidden congruence removes only $O(P/r+1)$ integers.

For each type select $a+1$ distinct activities with at least $a$ labels apiece. Activities with fewer than $a$ labels account for fewer than $ar$ labels in total. Any $a$ other activities account for $O(a(P/r+r))$ labels. Both are $o(P/\log P)$, even after reserving $O(a^2)$ labels for earlier types. Thus this selection succeeds, with disjoint label sets across types. For a point of the resulting grid give each vertex of each type a distinct label realizing the selected value.

Interpolation over $\mathbb F_r$ recovers $Z_F\bmod r$, as each individual degree is at most $a$. The number of types is fixed, so the grid is polynomial. The product of the chosen moduli exceeds $2^a$ by the prime number theorem. Chinese remaindering recovers every coefficient over the integers. The graph and queries can all be fixed before obtaining any answers.

\medskip\noindent\textit{Uniform construction.}
Start with $A=\max(a,2)$ and double until the inequalities, supplies and modulus product are adequate. The analysis guarantees $A=O(a+1)$ for fixed $L$ and a fixed type bound. All prime searches are polynomial by trial division. The direct orbit construction uses $O(aP^2)$ positions. The quotient construction has $O_L(aP)$ rings of length at most $4P^4$. Thus even writing every wire, and every bit of every query including unary precision, takes polynomial time. All intermediate integers in the decoding have polynomial bit length.
\end{proof}

\section{Why distant branches still suffice}

We finish the proof by evaluating the recovered polynomial at signed weights. All oracle queries use ordinary permutations.

Counting vertex covers of cubic planar bipartite graphs is $\sharpP$-complete by Xia, Zhang and Zhao~\cite{xia}. Complementation gives exactly the independent sets. Split disconnected inputs into components and multiply the answers, so take a connected input $G$. Choose an edge and replace it by a path of four edges, retaining one of the three new vertices as a marked vertex. Now replace every edge of the resulting graph by a path of length $L=3d+1$, choosing $d$ odd with $L$ larger than the requested fixed distance and girth bounds. This gives the core $F$. Use three types in Lemma~\ref{interp}. The original vertices have degree three. The marked vertex has degree two for $C$ and three for the low bits of $N$. The remaining internal vertices have degree two.
In each construction the prime graph is connected, planar and subcubic. Every edge of the graph before the final subdivision, including the bridge and ladder edges when present, becomes a path of even length $L$. This makes the graph bipartite. Every cycle has length at least $L$ and any two degree-three vertices are at distance at least $L$.

Set the three activities in $Z_F$ to $1,-1,-1$, respectively. Consider a path replacing one original edge, for prescribed membership bits of its two original endpoints. A pair of successive bits has compatibility matrix $T$, and an internal vertex has weight matrix $D_-$, where
\[
 T=\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad
 D_-=\operatorname{diag}(1,-1),\qquad (TD_-)^3=-I.
\]
Summing over internal vertices on a path of length $\ell$ gives $(TD_-)^{\ell-1}T$. For ordinary edges $\ell=L$, so this is $-T$. For the distinguished edge $\ell=4L=3(4d+1)+1$, and the matrix is again $-T$. The mark has activity $-1$ like the other internal vertices in both constructions, since interpolation has already recovered the polynomial of the core alone. Endpoint weights are counted once. Consequently
\[
            Z_F(1,-1,-1)=(-1)^{|E(G)|}\#\{\text{independent sets of }G\}.
\]
Correcting the sign proves both hardness assertions. This completes Theorem~\ref{main}.

\paragraph{Counting powers.}
A turn is fixed-point-free on positions exactly when $S=\{v:p_v\mid a\}$ is independent. Indeed, a ring of length $p_ip_j$ has a fixed position exactly when it is fixed pointwise, which requires both $i$ and $j$ in $S$. For the opening triangle the only independent sets are the empty set and the three singletons. Thus $48+24+12+8=92$ of the $105$ turns are fixed-point-free.

Cameron and Wu~\cite{wu} observed that counting fixed-point-free elements is $\sharpP$-complete for groups given by generator lists. Here one generator suffices, even though it is itself a witness to existence. The action on positions has a separate orbit for each ring, so this does not address their question about transitive groups.

\begin{corollary}\label{coeff}
Each of the following problems is $\sharpP$-complete under polynomial-time Turing reductions, even on the connected planar bipartite prime graphs of Theorem~\ref{main} with the same degree, girth and separation bounds.
\begin{enumerate}
\item Compute the coefficient of $z^j$ in the cycle polynomial $F_{\langle\pi\rangle}(z)=G_\pi(z,1)$ of Cameron and Semeraro~\cite{cam}.
\item Count the fixed-point-free powers $\pi^a$ with $0\le a<M$, giving $G_\pi(1,0)$.
\item Compute the coefficient of $z^j u^k$ in $G_\pi(z,u)$, even for $k=0$.
\end{enumerate}
Given a prime graph of treewidth $w$, we can compute the entire polynomial $G_\pi(z,u)$ in $2^{O(w+1)}\poly(n)$ bit operations.
\end{corollary}
\begin{proof}
For membership, guess a fixed-length binary encoding of $0\le a<M$ and test the requested statistics of $\pi^a$. For the first count, the $n+1$ coefficients give $C=G_\pi(2,1)/M$.

For the second count, use the core $H=F$ of Lemma~\ref{interp} with $a=|V(F)|$. Using the multiplicities in~\eqref{avg} and the characterization of fixed-point-free turns gives
\[
  G_\pi(1,0)=\sum_{I\text{ independent in }F}\ \prod_{v\notin I}(p_v-1).
\]
There is no need to isolate the independent sets by truncation. For each modulus $r$ in the lemma, avoid labels $p\equiv1\bmod r$. Dividing by $\prod_v(p_v-1)$ modulo $r$ gives activity $(p-1)^{-1}$ at a vertex labelled $p$. Each nonzero activity specifies just one residue class for $p$ modulo $r$, hence at most $O(P/r+1)$ labels in $[P,2P]$. The same supply argument as in the lemma therefore gives $a+1$ distinct activities per type, each realizable by $a$ distinct labels. Use disjoint label sets for different types. Interpolation and Chinese remaindering recover $Z_F$. We evaluate it at $(1,-1,-1)$ only afterwards, so no query has to realize $-1$. The signed-path calculation above completes the reduction on exactly the same graphs as for $C$.

For the third problem, summing the $n+1$ coefficients with $k=0$ gives the second count. All reductions use polynomially many queries in the explicit input size.

For the algorithm, retain the factor $p_v-1$ at every vertex outside $S$. For each edge $ij$ put $d_{ij}=\prod_{v\in S\cap\{i,j\}}p_v$. The ring contributes $z^{d_{ij}}$ for its cycles, with an extra factor $u^{p_ip_j}$ if both ends lie in $S$. Summing these products over $S$ gives $G_\pi(z,u)$ by the Chinese remainder theorem. Use the same binary variable elimination as in~\eqref{avg}. The degree in each variable is at most $n$, so a table entry has at most $(n+1)^2$ coefficients. Their sum is bounded by $G_\pi(1,1)=M$, since every partial assignment extends and all factor values at $(1,1)$ are positive integers. Since $M\le n!$, each table operation takes polynomially many bit operations.
\end{proof}
The first problem prescribes only the \emph{number} of cycles. The easy coefficient in Section~1 prescribes their entire length histogram.

\section{Deterministic approximation by cycle loss}\label{approx}

Corollary~\ref{coeff} shows that computing a coefficient of $G_\pi$ given its indices is $\sharpP$-hard. What if we ask only for terms whose $z$-degree is close to $n$, the degree contributed by the identity?

Here $\pi$ may be \emph{any} explicitly listed permutation of $n\ge1$ positions. Ring lengths may repeat, be even or equal one. Write $M=\ord(\pi)$ and consider the turns $\pi^a$ for $0\le a<M$.

The identity fixes all $2^n$ words. A turn with $D(a)$ cycles fixes $2^{D(a)}$. Its \emph{cycle loss} $h(a)=n-D(a)$ therefore measures exactly how much less it contributes to the orbit count. If $r(a)=n-\operatorname{fix}(\pi^a)$ positions move, the turn contributes $z^{n-h(a)}u^{n-r(a)}$ to $G_\pi$. These two deficits are the Cayley and Hamming weights studied below.

\begin{theorem}\label{precision}
Put $F(x)=(x/\log^2(2+x))^{1/3}$. For any explicit permutation the following deterministic algorithms use polynomial space.
\begin{enumerate}
\item For $1\le L\le n$, compute all coefficients $[z^{n-h}u^{n-r}]G_\pi$ with $0\le h\le L$ and $0\le r\le n$ exactly in $\exp(O(F(L)))\poly(n)$ bit operations.
\item Given a rational $0<\epsilon<1$, put $b=\lceil\log_2(1/\epsilon)\rceil$. Compute a rational $\widehat C$ satisfying
\[
            (1-\epsilon)C\le\widehat C\le C
       \qquad\text{in}\qquad
            \exp(O(F(b)))\poly(n,\bits(\epsilon))
\]
bit operations, where $C=G_\pi(2,1)/M$ counts binary word orbits.
\end{enumerate}
\end{theorem}

Taking $L=n$ recovers the entire polynomial. At the other extreme, since $h(a)\le r(a)$, the same table gives exact counts for any prescribed number of moved positions up to $L$. In particular, relative error $2^{-b}$ with $b=\lceil(\log_2(2+n))^3\rceil$ costs only polynomial time.

\subsection*{Why a short list of losses suffices}

We first deduce the approximation from the exact table. Normalize the orbit average by the contribution of the identity. Grouping turns by their order $t$ gives
\[
 S=\frac{MC}{2^n}=\sum_{a=0}^{M-1}2^{-h(a)}
   =\sum_{t\mid M}\varphi(t)2^{-h_t}\ge1,
 \qquad h_t=h(M/t).
\]
Here exponents are read modulo $M$. The $\varphi(t)$ elements of order $t$ generate the same subgroup and hence have the same cycles as sets of positions~\cite{lohrey}.

For each maximal prime power $q=p^j\parallel t$, assign $q$ to one cycle of $\pi^{M/t}$ whose length is divisible by $q$. Such a cycle exists because the order is $t$. The powers assigned to a cycle of length $d$ are pairwise coprime and their product divides $d$. Since $(x-1)+(y-1)\le xy-1$ for $x,y\ge1$, their contributions $q-1$ sum to at most $d-1$. Thus
\[
 c(t):=\sum_{p^j\parallel t}(p^j-1)\le h_t .
\]
An integer is determined by its maximal prime powers, and $\varphi(t)$ is the product of their totients. Using $\varphi(q)\le q-1$ and allowing every integer $q=j+1\ge2$ independently only increases the sum. Hence
\[
 \sum_{t\ge1}\varphi(t)2^{-c(t)/2}
 \le\prod_{j\ge1}(1+j2^{-j/2})
 \le\exp\Big(\sum_{j\ge1}j2^{-j/2}\Big)
 =\exp(4+3\sqrt2)<2^{12}.
\]
Put $L_0=24+2b$. Splitting each weight into two equal factors bounds the entire discarded tail by
\[
 \sum_{\substack{t\mid M\\h_t>L_0}}\varphi(t)2^{-h_t}
 \le 2^{-L_0/2}\sum_{t\ge1}\varphi(t)2^{-c(t)/2}
 <2^{-b}\le\epsilon .
\]
Because $S\ge1$, the relative error is at most $\epsilon$. Use $L=\min(n,L_0)$, sum the retained counts with weights $2^{n-h}$ and divide by $M$. All terms are nonnegative, so the estimate is from below. For $\epsilon=u_0/v_0$, the least $b$ with $2^b u_0\ge v_0$ is found by integer comparisons. Since $L\le24+2b$, the first time bound gives the second.

\subsection*{Computing the exact table}

What makes the running time depend on $L$? After removing the rings that must stay fixed, the others can still have total length much greater than $L$. We adapt the prime split of Czerwi\'nski et al.~\cite[proof of Theorem 2]{unary} for unary automata. Their size bound uses the total length of the input cycles. Here a ring containing two distinct large primes couples their choices. For each turn $a$, we charge only the endpoints $p$ of such pairs with $p\nmid a$. We sum the remaining choices with their exact multiplicities. This gives the bound $\exp(O(F(L)))\poly(n)$ even when many different pairs could change on different turns.

\paragraph{Counting residue choices.}
For each prime $p\mid M$ write $e_p=v_p(M)$ and $x_p=\min(v_p(a),e_p)$, taking $x_p=e_p$ if $a\equiv0\bmod p^{e_p}$. Exactly $\varphi(p^{e_p-x_p})$ residues modulo $p^{e_p}$ give this value, including one when $x_p=e_p$. The Chinese remainder theorem multiplies these counts. On a ring of length $d$, the number of cycles, loss and number of moved positions are
\[
  g_d=\gcd(d,a)=\prod_{p\mid d}p^{\min(x_p,v_p(d))},
  \qquad h_d=d-g_d,\qquad r_d=d\,\mathbf1_{g_d<d}.
\]
Multiply the ring monomials $X^{h_d}Y^{r_d}$ and sum over choices with their residue counts. We want only terms of $X$-degree at most $L$. The coefficient of $X^hY^r$ is precisely $[z^{n-h}u^{n-r}]G_\pi$.

\paragraph{Fix long rings and choose the small primes.}
If $g_d<d$, then $g_d\le d/2$. Every ring with $d>2L$ must therefore be fixed pointwise. Impose $x_p\ge v_p(d)$ for all its prime factors and remove that ring. Keep the original $e_p$ and residue counts. In particular, if $p^{e_p}>2L$, a ring attaining this power has forced $x_p=e_p$.

Why a cube root? Raising the threshold $R$ increases the number of small-prime choices but leaves fewer large primes to mark. The two bounds on the logarithms of these counts, derived below, have scales $R/\log R$ and $\sqrt{(L/R)/\log(2+L/R)}$. They balance at $R^3=\Theta(L\log L)$, where both are of order $F(L)$. We take
\[
 R=\left\lceil\bigl(2L\lceil\log_2(2L+2)\rceil\bigr)^{1/3}\right\rceil .
\]
Enumerate all allowed values of $x_p$ for $p\le R$. For $p\le\sqrt R$, either $x_p$ is forced or $p^{e_p}\le2L$, so there are at most $1+\log_2(2L)$ choices per prime. For $\sqrt R<p\le R$ there are at most six, since $p^6>R^3>2L$ and larger powers are forced. By the elementary prime-counting bound $\#\{p\le R:p\text{ prime}\}=O(R/\log R)$, the logarithm of the number of cases is
\[
 O\bigl(\sqrt R\log\log(4+L)+R/\log R\bigr)=O(F(L)).
\]

\paragraph{Record where large primes interact.}
Each remaining ring contains at most two primes above $R$, counted with multiplicity. Call it a \emph{pair ring} if it contains two distinct such primes. Each then occurs to the first power. Let $V$ be the set of large primes in pair rings. Mark precisely
\[
                   A=\{p\in V:x_p=0\}=\{p\in V:p\nmid a\}.
\]
For a pair ring the marks and the small-prime choices now determine $g_d$. A large prime $p$ contributes either $1$ or $p$ to this gcd, even if $p^2$ divides the length of some other ring.

\paragraph{Why the other values still matter.}
Take rings of lengths $71^2$, $71\cdot73$ and $73^2$ with $L=10{,}000$, so $R=67$. When neither prime is marked, the middle ring is fixed. On the first ring, $x_{71}=1$ gives loss $4970$ with weight $70$, while $x_{71}=2$ gives loss zero with weight one. The last ring behaves independently. Suppressing $Y$, the contribution from this case is
\[
 (1+70X^{4970})(1+72X^{5256})\pmod{X^{10001}} .
\]
The term of degree $10{,}226$ disappears. Marking all $x_p<e_p$ would conflate $x_p=0$ and $x_p=1$, which act differently on the middle ring.

\paragraph{A budget for the marks.}
For a turn of loss at most $L$, charge each $p\in A$ to one pair ring containing it. Its length $d$ exceeds $pR$. It loses at least $d/2$ cycles because $p\nmid a$. Each ring receives at most two charges, so
\begin{equation}\label{markbudget}
           R\sum_{p\in A}p\le 2\sum_{\text{charged rings}}d\le4L .
\end{equation}
The middle sum counts each charged ring once, even if both endpoints charge it.

Put $s=\lfloor4L/R\rfloor$. For each $A\subseteq V$ with $\sum_{p\in A}p\le s$, take one disjoint cycle of length $p$ for each of its primes and pad with fixed points to degree $s$. The resulting permutation has order equal to the product of those primes. Distinct subsets thus give distinct element orders in the symmetric group on $s$ points. By Erd\H{o}s and Tur\'an~\cite[Theorem I, Eq.~(1.3)]{et}, the number of subsets is at most
\[
  \exp\bigl(O(\sqrt{s/\log(2+s)})\bigr)=\exp(O(F(L))),
\]
since $s=\Theta(L^{2/3}/\log^{1/3}(2+L))$. Enumerate the sets in increasing prime order, using only primes that allow $x_p=0$. Stop extending a prefix as soon as the next prime exceeds the remaining budget. Each visited prefix is itself a distinct subset within budget, and a scan for extensions costs polynomial time.

\paragraph{Summing the remaining choices.}
Fix the small-prime choices and the marked set. Keep all long-ring restrictions. In addition, require $x_p=0$ on $A$ and $x_p\ge1$ on $V\setminus A$. The pair rings and those without large primes now give fixed monomials. Each other ring involves just one distinct large prime $p$. Collect these rings in $\mathcal D_p$, keeping repetitions. For every large prime dividing $M$ multiply in
\[
       \sum_{x\ {\rm allowed}}\varphi(p^{e_p-x})
            \prod_{d\in\mathcal D_p} X^{h_d(x)}Y^{r_d(x)} .
\]
An empty $\mathcal D_p$ still contributes its residue count. Multiply by the fixed monomials and the small-prime weights once, then add over cases. Every valuation vector of loss at most $L$ meets the budget and selects exactly one enumerated case. All losses are nonnegative, so discarding terms above degree $L$ in $X$ at any stage is exact.

\paragraph{Cost.}
The two enumerations together take $\exp(O(F(L)))$ cases. Trial division of the explicit ring lengths suffices. Compute $R$ by integer bit lengths and a rounded-up integer cube root. Each table has at most $(L+1)(n+1)$ entries. Partial coefficients count residue choices on disjoint prime coordinates and are at most $M\le n!$. The final orbit sum has numerator at most $M2^n$ and denominator $M$. Thus each case takes polynomially many bit operations. Depth-first enumeration reuses the tables and uses polynomial space. This proves Theorem~\ref{precision}.

\paragraph{Why charge one turn at a time?}
For large $L$, form a path on the increasing primes in $[2\sqrt L/3,7\sqrt L/10]$. Each prime exceeds $R$. Each edge $pq$ gives a ring of length $pq$. By the Chinese remainder theorem any vertex can be the sole mark, with incident rings of total length at most $0.98L$. Each changing ring loses at least $4L/9-7\sqrt L/10>L/3$ cycles, so at most two edges change in a turn of loss at most $L$.

The prime number theorem gives $\Theta(\sqrt L/\log L)$ vertices and total ring length $\Theta(L^{3/2}/\log L)$. Czerwi\'nski et al.~\cite[proof of Theorem 2]{unary} use $P$ for the primes whose residues they enumerate jointly. Every path prime except possibly the last lies in $P$, since it falls below their cutoff or shares a ring with a larger prime at or above that cutoff. Enumerating all residues modulo the product of the included path primes alone takes $\exp(\Theta(\sqrt L))$ steps.

\subsection*{Comparison with randomized approximation}

Jerrum~\cite{j93,jerrum} gave a sampling approach for cyclic groups. See also Goldberg~\cite[Section 5.5]{survey}. A deterministic fully polynomial-time approximation scheme already follows by a short argument from the estimate preceding (A.4) in~\cite{j93}. We give a direct version to clarify what the sharper precision bound adds.

Give each turn $a$ probability $\mu(a)=2^{D(a)}/(MC)$. For $q=p^{e_p}$ fix a residue modulo $M/q$. Among the $q$ extensions modulo $M$, the one divisible by $q$ maximizes every ring gcd. Each other extension loses at least $q-q/p\ge q/2$ cycles on a ring divisible by $q$, since the gcd on that ring falls by a factor of at least $p$. Comparing weights within each class gives
\[
                 \mu\{a:q\nmid a\}\le(q-1)2^{-q/2}.
\]
Requiring divisibility by every such $q>K=4(b+10)$ discards probability at most $\sum_{j>K}j2^{-j/2}<2^{-b}$ by the geometric series. The surviving subgroup has order dividing $\lcm(1,\ldots,K)=\exp(O(K))$ by Chebyshev's estimate. Direct summation is therefore polynomial in $1/\epsilon$ and the input length. Alternatively, enumerate divisors $t\mid M$ with $c(t)\le L_0$ by appending prime powers in increasing order of their primes, pruning above budget. The tail estimate still applies since $c(t)\le h_t$. Each such $t$ occurs as an order on $2L_0$ positions, since $q\le2(q-1)$ lets us use disjoint cycles of the maximal prime-power lengths and pad with fixed points. Thus Erd\H{o}s and Tur\'an~\cite[Theorem I]{et} bound their number by $\exp(O(\sqrt{L_0/\log(2+L_0)}))$. The cube root in Theorem~\ref{precision} comes from summing many orders together.

\section{Prescribing only the number of cycles}\label{positive}

We return to distinct rings of length $p_up_v$ for distinct odd primes. We ask whether a specified coefficient of $G_\pi(z,1)$ is positive. The \emph{Cayley weight} of a permutation is its distance from the identity using all transpositions. This is the number of positions minus the number of cycles, since a transposition changes the count by one and an $s$-cycle uses $s-1$ transpositions. Thus a turn with $j$ cycles has Cayley weight $n-j$. Its \emph{Hamming weight} is the number of moved positions. In the opening example the turn by $15$ has Cayley weight $71-23=48$ and Hamming weight $71-15=56$.

For groups given by a list of generators, Buchheim and J\"unger~\cite{bj} proved NP-completeness of deciding whether a fixed-point-free element exists, the Hamming target $n$. Cameron and Wu~\cite{wu07,wu} proved NP-completeness for prescribed Hamming and Cayley weights even for elementary abelian $2$-groups. With one generator, the Hamming target $n$ is easy. It suffices to check $\pi$ itself, since its fixed points persist under every power.

Buchheim, Cameron and Wu~\cite{buchheim} study distance from a supplied permutation to a subgroup. Rosowski~\cite[Theorems 1 and 2]{rosowski} proves hardness even for cyclic subgroups. In his Hamming and Cayley reductions, the blockwise bounds on matches and cycles, respectively, force equality whenever the distance meets the threshold. In both constructions the elements being weighed are $\tau\pi^{-a}$ in a coset. The reference $\tau$ shifts equal-length rings by different amounts, so $\tau\notin\langle\pi\rangle$. Here we ask for the weight of $\pi^a$ itself. This addresses a direction suggested in Section~4 of his paper.

\begin{theorem}\label{positivity}
Deciding whether some power of $\pi$ has exactly $j$ cycles is $\mathsf{NP}$-complete, even for connected planar subcubic prime graphs with arbitrarily large fixed girth and separation between vertices of degree three. It is polynomial-time solvable at bounded treewidth. We make no bipartiteness assertion for this lower bound.
\end{theorem}
\begin{proof}
A turn in $[0,M)$ is a polynomial-size certificate, and Corollary~\ref{coeff} gives the algorithmic assertion. By~\eqref{avg}, or directly by expanding the gcd sum, the possible numbers of cycles are exactly $m+E(S)$, since each subset $S$ can be realized by a turn.

Start from an instance $(G,k)$ of Independent Set on 2-connected cubic planar graphs, an $\mathsf{NP}$-complete restriction~\cite[proof of Theorem 9]{johnson}. Assume $1\le k\le |V(G)|$. Subdivide one edge twice to obtain a graph $D$ with new vertices $a,b$. Its independence number is $\alpha(G)+1$. Any independent set of $G$ can be extended by one new vertex. Conversely, if both old ends of the subdivided edge are selected, both new vertices are excluded and deleting one old end suffices. Otherwise discard at most one new vertex.

Replace each edge of $D$ by a path of length $L=2d+1\ge3$ exceeding the required constants. Write $O$ for the old vertices of $D$ and $I$ for the added internal vertices of the paths. Our two quotas are
\[
                        K=k+1\quad\text{in }O,\qquad
                        J_0=d|E(D)|\quad\text{in }I .
\]
Each path has $2d$ internal vertices and allows $d$ of them in an independent set unless both endpoints are selected, when at most $d-1$ are possible. Thus an independent set meeting both quotas exists precisely when $\alpha(G)\ge k$.

Put $s=|O|+|I|$ and take $X\ge1000s^3$, with $D_0=\lfloor X/(100s)\rfloor$. Give $I$ distinct prime labels in an interval of width at most $D_0$ inside $[X,2X]$. Give $O$ distinct primes in an interval of that same maximum width inside $[s^2X,2s^2X]$. Bucket the primes in the two ranges. There are $O(s)$ and $O(s^3)$ buckets, respectively. The prime number theorem guarantees adequate buckets at polynomial $X$, for instance $X=s^{10}$ asymptotically. Doubling until successful gives a uniform polynomial construction. Let $U_0,V_0$ be the respective largest predecessor values $p_v-1$ on $O,I$. Use the even target increment
\[
                              T_0=3KU_0+2J_0V_0.
\]

For slack, take consecutive odd primes starting at three until the sum $R$ of their predecessors first reaches $3sD_0$. These predecessors have subset sums covering every even number from zero to $R$. Write $w_i$ for the $i$th weight and $R_i$ for the sum of the first $i$, with $R_0=0$. We have $w_1=2$. If $w_i\le R_{i-1}+2$, Bertrand's postulate gives
\[
 w_{i+1}\le2w_i\le w_i+R_{i-1}+2=R_i+2.
\]
Thus the even intervals obtained with and without the new weight join without gaps. Minimality gives $R<6sD_0+2<X/10$, so the new primes are smaller than $X$.

Attach a path at $a$ with attachment points spaced $L$ edges apart, the first at distance $L$ from $a$. End the path at the last attachment point. Place one leaf with each slack prime at its own attachment point. From $b$ add a separate path of length $L$. Give all new nonleaf path vertices and the terminal at the end of the separate path distinct primes exceeding both $T_0+2$ and every label used so far. These are blockers. The old vertices now have degree three and the internal core vertices have degree two. The attachments preserve the required graph restrictions.

Set $j=m+T_0$ using the final edge count $m$. Selecting a blocker overshoots $T_0$, as does selecting both ends of a core edge since $(X-1)^2>T_0$ by $T_0\le6s^3X+4sX$. The remaining possibilities are independent sets of the core and arbitrary choices of slack leaves. With $i$ old and $r$ internal vertices, their increment differs from $3iU_0+2rV_0$ by at most $3sD_0+R<X/5$. If $i\ne K$, the latter number differs from $T_0$ by at least $3(s^2X-1)-4sX>X/5$, since $s\ge4$ even before subdivision. If $i=K$ but $r\ne J_0$, it differs by at least $2(X-1)$. Thus both quotas are forced. Conversely a choice meeting them falls short by an even number at most $3sD_0$, filled exactly by the leaves. There are $O(X)$ leaves, the blocker labels can be chosen polynomially bounded by the prime number theorem, and every position cycle can be written out. This proves the many-one reduction.
\end{proof}

\section{Prescribing the number of moved positions}

The previous reduction charges a selected vertex even when it has no selected neighbour. Hamming weight behaves differently. A ring is fixed pointwise if and only if both of its primes divide the turn. Otherwise every position on it moves. Thus the number of fixed positions is
\begin{equation}\label{fixed}
             f(S)=\sum_{uv\in E(H[S])}p_up_v,
             \qquad S=\{v:p_v\mid a\}.
\end{equation}
All $S$ occur. Even two sets inducing the same number of edges can have different sums. We will represent a vertex choice by a pair of selected endpoints and correct the small differences between their products.

\begin{theorem}\label{hamming}
Deciding whether some power of $\pi$ has a prescribed Hamming weight is $\mathsf{NP}$-complete, even for connected planar subcubic prime graphs with arbitrarily large fixed girth and separation between vertices of degree three. It is polynomial-time solvable at bounded treewidth. We make no bipartiteness assertion for this lower bound.
\end{theorem}
\begin{proof}
A turn is again a polynomial-size certificate. For the algorithm, sum $u^{f(S)}$ over subsets by binary variable elimination, using the factor $u^{p_up_v}$ when both endpoints of an edge are selected and $1$ otherwise. Each $S$ represents a positive number of turns, so the resulting polynomial and $G_\pi(1,u)$ have the same set of exponents with positive coefficients. The subset sum has degree at most $n$ and coefficients at most $2^{|V(H)|}$. Test for a positive coefficient at $n$ minus the requested weight.

\medskip\noindent\textit{Representing the choices.}
Start with an instance $(G,k)$ of the same cubic planar Independent Set problem as in Theorem~\ref{positivity}. Colour the edges red and blue so that both colours occur at every vertex. To do so, add a temporary vertex adjacent to all vertices and start an Euler tour there. Such a tour exists since the original vertices now have degree four and the new vertex has even degree by $3|V(G)|=2|E(G)|$. Alternate colours along the tour. Every original vertex has two edges of each colour before the temporary vertex is deleted. A failure to alternate across the end of the tour can occur only at the temporary vertex.

Choose a fixed integer $d$ greater than both requested bounds and at least two. Replace every edge by an alternating path of $2d+1$ edges starting and ending in its original colour. Call the resulting graph $D$ and put $K=k+d|E(G)|$. Then $\alpha(D)=\alpha(G)+d|E(G)|$. Each original independent set extends by $d$ internal vertices per path. Conversely, for a set of selected original vertices, every original edge with both ends selected loses at least one of these $d$ places. Deleting one endpoint per such edge leaves an independent set in $G$.

Split each vertex $v$ of $D$ into a pair $v^+,v^-$ joined by a \emph{pair edge}. Join plus endpoints along red edges and minus endpoints along blue edges. Call the red and blue edges conflicts. A fully selected pair will encode one chosen vertex. Adjacent choices then force a conflict. The split preserves planarity because at degree at most three the two colours form consecutive groups in the cyclic order. Each original vertex gives one degree-three vertex and each internal vertex gives none. Contracting pair edges recovers $D$ and cannot increase distances. Any cycle projects to a nonempty closed trail of distinct edges of $D$, so girth does not decrease.

\medskip\noindent\textit{Separating the costs.}
Take $s\ge\max(10,|V(D)|)$ and put $P=s^8$. Label the plus vertices with distinct primes in $[s^2P,2s^2P]$ and the minus vertices with distinct primes in $[P,2P]$. Within each range use a single interval of width at most $s^2$. The prime number theorem and bucketing give $\Omega(s^2/\log s)$ primes in some such interval of each range. Double $s$ from its lower bound until both choices succeed. Let $U,V$ be the respective maxima. Selecting both endpoints of exactly $i$ pair edges contributes a total in
\[
           [iUV-\Delta,iUV],\qquad \Delta=s^3(U+V),
\]
since each product falls short of $UV$ by at most $s^2(U+V)$ and $i\le s$.

We use a matching of additional edges with distinct odd prime labels below $P$ to absorb the error in the pair products. For the absolute constant $B_0=571706$, the edge products have total $R$ with
\begin{equation}\label{slack}
  R\ge 2B_0+\Delta,\qquad R+\Delta+B_0<P^2,\qquad
  [B_0,R-B_0]\cap\mathbb Z\ \text{contained in their subset sums}.
\end{equation}
We prove this interval claim at the end of the reduction. Arrange the matching edges on a single path. Insert a fresh vertex between each two consecutive edges and one at the start, joining the start to a split endpoint of an internal vertex $d$ steps along a subdivided edge. The new branch is at distance at least $d$ from the others, since its image in $D$ is at least that far from every original vertex. Adding this path preserves planarity and creates no cycle.

\medskip\noindent\textit{Forcing exactly $K$ choices.}
Target $T=KUV+B_0$ fixed positions, hence Hamming weight $n-T$. Give the inserted vertices distinct prime labels larger than $T$ and all earlier labels. No edge incident to such a vertex can contribute in a solution. An inserted vertex selected alone is harmless. Every subset of the matching is realizable by taking just the corresponding endpoints on the path.

A red conflict costs at least $s^4P^2>T$, since $K\le s$ and $UV\le4s^2P^2$. All blue conflicts together cost at most $6sP^2$, since $D$ has at most $3s/2$ edges. If $i<K$, even $(K-1)UV+6sP^2+R<T$ as $UV\ge s^2P^2$. If $i>K$, the pair edges alone exceed $T$ by~\eqref{slack}. With $i=K$, any blue conflict costs at least $P^2>\Delta+B_0$. Thus the $K$ fully selected pairs must represent an independent set of $D$. Conversely select the pairs of any independent $K$-set and no other split vertices. The missing amount is in $[B_0,B_0+\Delta]$, attainable by~\eqref{slack}. This proves the equivalence.

\medskip\noindent\textit{Constructing the matching in~\eqref{slack}.}
Begin with the twelve edges in the table, with all endpoint primes distinct. For the initial interval take exactly one edge per row.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
First edge & Second edge & Difference\\
\midrule
$223\cdot269=59987$ & $239\cdot251=59989$ & $2$\\
$227\cdot389=88303$ & $233\cdot379=88307$ & $4$\\
$257\cdot349=89693$ & $271\cdot331=89701$ & $8$\\
$283\cdot397=112351$ & $313\cdot359=112367$ & $16$\\
$281\cdot307=86267$ & $211\cdot409=86299$ & $32$\\
$293\cdot461=135073$ & $337\cdot401=135137$ & $64$\\
\bottomrule
\end{tabular}
\end{center}
The six smaller products sum to $571\,674$. By binary expansion their sum can increase by any even number from $0$ to $126$. An optional edge $3\cdot11=33$ therefore gives every increment from $32$ through $127$. The total weight of \emph{all} thirteen initial edges is
\[
 R=571\,674+571\,800+33=1\,143\,507,\qquad R-B_0=571\,801.
\]
Thus the attainable sums include all $96$ integers in $[B_0,R-B_0]$.

Whenever this interval contains $W=R-2B_0+1$ integers, adding an optional edge of weight $z\le W$ extends the interval by $z$ with no gap. Append
\[
          7\cdot13,\quad 5\cdot37,\quad 17\cdot19,\quad
          23\cdot29,\quad 31\cdot41 .
\]
The successive sizes are $187,372,695,1362,2633$. Pair the consecutive primes from $43$ through $197$ in order. The first eight weights are $2021,3127,4087,5183,6557,8633,10403,11663$, each within the current size. The size is now $54307>197^2$ and reaches $261803$ after all sixteen pairs. Resume consecutive pairing at $463$. The first four new pairs end at $467,487,499,509$ and each product is below $261803$.

For every subsequent pair ending at prime $x$, the interval $(x/2,x]$ contains at least ten primes by Laishram's bound $R_{10}<p_{30}=113$ for the tenth Ramanujan prime~\cite[Theorem 3]{sondow}. Here $p_{30}$ denotes the thirtieth prime. From the fifth pair of this final run onward, the last ten primes up to $x$ form the current pair and its four predecessors. Each preceding product exceeds $(x/2)^2$, so the four together contribute more than $x^2$, enough for the current product. Stop as soon as $R\ge2B_0+\Delta$. Since $\Delta\ge s^5P$, this happens in the final run of consecutive pairs. The extension rule gives $R<2B_0+2\Delta+1$. As $\Delta\le2s^3(s^2+1)P$ and $s\ge10$, we get $R+\Delta+B_0<P^2$ and $2R<P^2$. The final prime $x$ satisfies $x^2<2R$ by Bertrand's postulate applied to its predecessor. Thus every matching label is below $P$.

All searches and the number of path vertices are polynomial in $s$, with $s=O(|V(D)|+1)$. The prime number theorem gives enough polynomially bounded labels above $T$ for the inserted vertices. Trial division and explicit writing of the resulting permutation take polynomial time. This completes the many-one reduction.
\end{proof}

\subsection*{Movement and extreme weights}

Following Cameron and Wu~\cite{wu}, define the \emph{movement} of a permutation $g$ on $n$ positions by
\[
  \operatorname{mov}(g)=\max_{A\subseteq\{1,\ldots,n\}} |g(A)\setminus A|.
\]
This counts one direction across the cut, half the size of the largest symmetric difference. For instance, a $15$-cycle moves all $15$ positions but has movement $7$. Exact movement in groups given by generator lists is already NP-complete~\cite{wu}. In our setting it follows directly from Theorem~\ref{positivity}.

\begin{corollary}\label{mov}
Deciding whether some power of $\pi$ has a prescribed movement is $\mathsf{NP}$-complete under the same graph restrictions as in Theorem~\ref{positivity}. It is polynomial-time solvable at bounded treewidth.
\end{corollary}
\begin{proof}
A cycle of length $s$ contributes at most $\lfloor s/2\rfloor$ exits from $A$, since the directed edges leaving $A$ have disjoint endpoints. Number the positions from $1$ to $s$ in cyclic order and take the even ones to attain the bound. The choices on different cycles are independent. The alternating choice and the per-cycle bound appear in Praeger~\cite[pp.~439, 441]{praeger}. For the formula see also Alaeiyan~\cite[Lemma~2.1]{alaeiyan} and Liu and Lu~\cite[Lemma~2.1]{liu}, both citing Hassani et al.~\cite[Lemma~2.1]{hassani}. Every cycle of $\pi^a$ has odd length because its length divides that of an original ring. Hence
\[
    2\operatorname{mov}(\pi^a)
     =\sum_{Q\text{ cycle of }\pi^a}(|Q|-1)=n-D(a).
\]
Thus movement $t$ is equivalent to $n-2t$ cycles, giving membership in $\mathsf{NP}$ and the algorithm. Conversely, map a cycle target $j$ to $(n-j)/2$ on the same permutation when $0\le j\le n$ and $n-j$ is even. All other targets are impossible and can be mapped to movement $1$. Indeed, a nonidentity power acts nontrivially on some ring of length $pr$ with primes $3\le p<r$. On that ring it has at most $r$ cycles, hence movement at least $r(p-1)/2\ge5$. This proves the many-one reduction without changing the prime graph.
\end{proof}

In the opening example, the turn by $15$ has movement $(71-23)/2=24$.

The same distinction between a group and a coset applies to movement. In Rosowski's Cayley construction~\cite[Theorem 2]{rosowski}, the elements $\tau\pi^{-a}$ rotate odd rings. Halving the forced Cayley target therefore gives hardness for exact movement in that coset.

\paragraph{Extrema are easier.}
For all three weights the maximum is attained by $\pi$. Taking a power can only split cycles and enlarge the fixed set, and movement here is half the Cayley weight. The minimum positive weight is attained among $\pi^{M/p}$ for primes $p\mid M$. Indeed, an element of order $h>1$ has a power of order $p$ for any prime $p\mid h$, and all generators of the unique subgroup of order $p$ have the same cycle type. The list is polynomial in the explicit input size. For the minimum Hamming weight see also Rosowski~\cite[Section 4]{rosowski}.

\section{Graph restrictions and attribution}\label{transfer}

We use the framework of Johnson et al.~\cite[Theorems 1, 2, 5 and 6]{johnson}. All injective odd prime labellings are allowed. The argument for Corollary~\ref{struct} applies also to Corollary~\ref{coeff} and to the weight problems in Theorems~\ref{positivity} and~\ref{hamming} and Corollary~\ref{mov}.

If a graph class has unbounded treewidth, every fixed planar graph occurs as a minor in some member by Robertson and Seymour~\cite{rs}. A subcubic minor is also a topological minor. In each branch set take a tree connecting the at most three ends of incident edges, and use their median as a center, taking the repeated end if two ends agree. The branches to the ends meet only at the center. A topological-minor-closed class of unbounded treewidth therefore contains all the planar subcubic graphs required in Theorem~\ref{main}.

For finitely many forbidden subgraphs, suppose first that one forbidden graph is a disjoint union of paths and subdivisions of three-leaf stars, allowing isolated vertices. Such a graph occurs as a subgraph whenever it occurs as a minor. The previous argument gives a subdivision, and truncating its arms and paths recovers the graph as an ordinary subgraph. Excluding a fixed forest minor bounds pathwidth by the theorem of Bienstock, Robertson, Seymour and Thomas, as stated in~\cite[Theorem 5]{johnson}. Excluding the empty graph gives the empty class. In all remaining cases each forbidden graph contains a cycle, a vertex of degree at least four, or two vertices of degree three in one component. Taking $L$ larger than all the forbidden orders excludes all three possibilities in the required subgraphs. This proves Corollary~\ref{struct}. The argument does not classify arbitrary hereditary families or families with extra restrictions on prime labels.

\paragraph{Finite checks.}
The \href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/3b1cc81551078e82d8c3cf05a05865edf31d623e/one-permutation-word-orbits}{GitHub reproduction package} (commit \texttt{3b1cc8155107}) provides a driver and expected outputs for thirteen checks using the ancillary files. A supplementary check in the same package covers Lemmas~\ref{bridge} and~\ref{up} and Theorem~\ref{hamming}.

The accompanying programs compare the moments with direct divisor inversion. All moments and residues agreed in 1,600 small tests. An ordered-copy computation without histograms also checked all 31 required moments on a triangle, a path and a star at precisions 9, 12 and 13, respectively. Direct divisor inversion on a triangle and a square verified the orbit decoder without a ladder.

A separate test compared interpolation from 10,504 prime-labelled evaluations with enumeration of 7,418,537 independent sets. It checked the more general polynomial substitution with weight $x$ on old vertices and $-1$ on internal vertices. Six further tests used marked paths of lengths 16 and 40, with arithmetic interpolation on subdivided prisms of up to 175 core vertices. Their corrected counts were 13, 35 and 81 for the three source prisms at each length. For Theorem~\ref{positivity}, the attainable targets agreed with direct independent-set enumeration in 56 threshold comparisons on four graphs and two subdivision lengths. We checked normalization against orbit sums separately. No test builds the full asymptotic construction or its truth table.

For Theorem~\ref{hamming} the program checks the matching certificate, including the initial interval by exact subset sums. It checks degrees, girth, connectivity and branch distances on twelve split graphs. For $G=K_4$ and $d=2$, it sums possible contributions along the six paths with actual prime labels. Allowing all matching totals in $[0,R]$ or only the guaranteed totals in $[B_0,R-B_0]$ gives the same answer for all four targets. Only $k=1$ is feasible. These tests are separate from the proof.

For Corollary~\ref{coeff}, we compared the bivariate polynomial with direct enumeration of $47{,}790$ turns across all $46$ labelled graphs without isolated vertices on two to four vertices, using the first odd primes in order. All coefficients agreed. A separate $300$-point interpolation modulo $101$ recovered the five independent sets of $K_4$ from fixed-point-free counts on a $34$-vertex subdivision. We computed these counts by recursion on allowed residues.

For Corollary~\ref{mov}, direct maximization over subsets verified the movement formula on all powers of one representative of each cycle type on $1$ to $12$ positions. Of the $2{,}139$ cases, precisely the $1{,}081$ with only odd cycles had twice the movement equal to the Cayley weight.

For Theorem~\ref{precision}, the truncated tables agreed with explicit permutation traversal for $13{,}478$ choices of cycle type and loss bound across $2{,}713$ types. A separate check counted orbits directly on $497{,}042$ binary words across $271$ cycle types. An independent valuation sum matched all $955$ further tables, including the square-ring example. The relative error bound held in $2{,}000$ checks on $250$ inputs at eight precisions.

\paragraph{What remains open.}
Can the dependence on $b$ in Theorem~\ref{precision} be improved? A bound polynomial in both $n$ and $b$ would recover $C$ exactly by taking the ceiling at $\epsilon=2^{-(n+1)}$, since $C\le 2^n$. By Theorem~\ref{main} this would imply $\FP=\sharpP$. Can the moment algorithm at arbitrary unary precision be made fixed-parameter tractable in treewidth alone? What changes if the prime labels are prescribed?

Do the Cayley and Hamming lower bounds persist for bipartite prime graphs? On odd rings the answer for movement is the same as for Cayley weight. The odd paths in both reductions explain one obstacle. On a path of $2d+1$ edges, selecting both endpoints reduces the maximum number of independent internal vertices from $d$ to $d-1$. Selecting just one endpoint has no such effect. On a path of $2d$ edges, even a single selected endpoint causes that loss. In the counting reduction, interpolation lets us assign weight $-1$ to internal vertices and cancel unwanted contributions on even paths (Sections~4--5). This cancellation does not carry over to the existence tests.

\end{document}